%% file: FourPlayers.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,enumitem}
\usepackage[a4paper,top=27mm,bottom=28mm,left=29mm,right=29mm,headheight=14pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{18374A}
\definecolor{link}{HTML}{12556A}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfauthor={Fouad Belhia},pdfsubject={Four-player XOR games and communication complexity},pdfkeywords={XOR games, quantum entanglement, communication complexity, additive combinatorics, Lean 4},pdftitle={Perfect four-player XOR games with exponentially small classical bias}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\setlist{itemsep=1pt,topsep=4pt}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}

\newcommand{\1}{\mathbf 1}

\newcommand{\tr}{^{\mathsf T}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\End}{End}

\newcommand{\cl}{\mathrm{cl}}

\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon \nolinkurl{#1}}}

\newcommand{\abs}[1]{\left|#1\right|}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Perfect four-player XOR games with\\[3pt]
exponentially small classical bias\par}
\vspace{11pt}
{\normalsize Contributed by Fouad Belhia\par}
\vspace{4pt}
{\small December 2026\quad$\cdot$\quad AI-generated manuscript (see Section~\ref{sec:scope})\par}
\end{center}
\begin{abstract}
We construct a sequence of four-player XOR games with perfect finite-dimensional
quantum strategies and classical bias exponentially small in the bit length
of each question. Every pair of questions is independent and uniform, and
determines the entire tuple. Four is the smallest possible number of players.
The construction uses four distinct cyclic orders in an abelian group of
exponent $1024$. A contraction of two coordinates cancels an order-three
operator. A small commutator would force a binary matrix at rank distance
at least $d/2$ from every scalar to commute with three prescribed matrices
up to errors of rank at most $d/16$. We rule this out by counting.
This bounds all local quadratic phases simultaneously. A polynomial inverse
theorem for $U^3$ then controls arbitrary complex local tests. The resulting
total Boolean function has linear randomized communication complexity and
an entanglement-assisted protocol using three classical bits at error
$1/3$, or six bits at error $1/4$. We also prove a limitation for complete binary linear
supports with surjective pair projections.
\end{abstract}

\section{The four-player threshold}\label{sec:intro}

A referee samples a tuple of questions, sends one question privately to each
player and specifies a target sign as a function of the tuple. A strategy wins
when the product of the replies in $\{\pm1\}$ equals this sign. Its bias is the
expected product of the sign and the replies, or twice its winning probability
minus one. Write $\beta_{\cl}$ for the largest classical bias and $\beta^*$ for
the supremal bias with a shared finite-dimensional quantum state and local
measurements. Players do not communicate during the game. Shared randomness
leaves $\beta_{\cl}$ unchanged by convexity.

Bannink, Bri\"et, Buhrman, Labib and Lee asked whether a fixed number $t$
of players can have $\beta^*=1$ and $\beta_{\cl}\to0$ \cite[Question~1.1, STACS Question~1]{BB}.
Bri\"et and Vidick had earlier asked for a large additive gap
\cite[\S5]{BV}. A six-player construction of Barez \cite[Theorem~1.1]{Bare}
gives an exponential separation. The earlier parity game of Brassard,
Broadbent and Tapp \cite[Theorems~1--2]{BBT} has perfect quantum play
and classical bias $2^{1-\lceil t/2\rceil}$ on uniform promised inputs,
which tends to zero as the number of players grows. We determine the
sharp threshold for fixed $t$. We are not aware of an earlier four-player
construction with perfect quantum bias and vanishing classical bias.

\begin{thm}\label{thm:main}
There is an absolute $c>0$ such that for every positive even integer $d$
there are a finite abelian group $A$ of order $2^{56d}$ and exponent $1024$,
an endomorphism $T$ of $A$ and a function $s:A^2\to\{\pm1\}$ with the
following properties. For $v=(x,y)$ uniform in $A^2$ the questions are
\begin{equation}\label{eq:questions}
  P_1v=x,\qquad P_2v=y,\qquad P_3v=x+y,\qquad P_4v=x+Ty .
\end{equation}
Every pair $(P_i,P_j)$ with $i\ne j$ is bijective. A shared pure state of
local dimension $2|A|$ and binary observables realize correlation $s(v)$
at every promised question tuple and zero at every other tuple. For all
$f_i:A\to\C$ with $|f_i|\le1$,
\begin{equation}\label{eq:bias}
  \abs{\E_{v\in A^2}s(v)\prod_{i=1}^4 f_i(P_i v)}\le 2^{-cd}.
\end{equation}
\end{thm}

The bound includes deterministic classical strategies. The sign is a function of the questions because the first two recover $v$.
Assign any value outside the support, with probability zero there.
Taking $d=2(n+1)$ gives a single sequence with $\beta^*=1$ and
$\beta_{\cl}\to0$. Perfection is attained on every input of positive
probability. Theorem~\ref{thm:min}
below gives $\beta_{\cl}\ge1/2$ at three players even for commuting-operator
value one. A constant question with a fixed answer pads a game to any larger
number of players. This determines all fixed $t$ in the perfect-bias question.
The argument gives no classification for the variant in which the
quantum bias need only exceed a fixed positive constant below one.

\begin{cor}\label{cor:comm}
In the number-in-hand model with a designated player giving the output,
the promise function in~\eqref{eq:questions} has an exact three-bit protocol
with prior entanglement. Extend the function by $+1$ off the promise. The
total function admits a three-bit entanglement-assisted protocol with
worst-case error $1/3$. With six bits the error drops to $1/4$ and the
answer on the promise is exact. Both functions have classical randomized communication
complexity $\Theta(d)$ at error $1/3$.
\end{cor}

\paragraph{How the construction works.}
A quadratic phase on $A^2$ can be implemented by simultaneous local
translations when its polar form splits into local bilinear forms. These
forms may be asymmetric. The obstruction is to making all the local forms
\emph{symmetric} at small cost in rank. Asymmetry is precisely the freedom
provided by the order of multiplication of the local translation operators.
The symmetric alternative would let scalar quadratic functions simulate them.

We exploit the difference using four orders $16,64,256,1024$. Each order
carries two copies of a $d$-dimensional module. An order-three rotation
gives bijective question pairs. A weighted sum of three matrix entries removes
the rotation from a commutation equation. Multiplication by a suitable power
of two then isolates one binary coefficient on each end of an edge joining
two orders. Three identity edges tie these coefficients together. Three
more edges enforce incompatible requirements on this common coefficient.
All estimates hold against local functions chosen after the game is fixed.
Only the choice of three binary matrices is probabilistic.

\paragraph{Relation to earlier work.}
The passage from quadratic tests to arbitrary tests follows the conditional
correlation argument of Barez \cite[Lemmas~6.1--6.2 and \S7]{Bare}.
His six-player game uses a graph state and qubit Pauli measurements.
The use of a rank obstruction to quadratic responses and the strategy
of excluding low-rank approximate commutation by counting also have a
direct precedent in \cite[Lemmas~4.4 and 5.1]{Bare}. His proof selects
one irreducible matrix and tests two low-rank conditions. Here a single
endomorphism on unequal cyclic orders encodes three independent matrix
tests. For the analytic step,
each of the other players supplies a separate differencing direction. Candela,
Gonz\'alez-S\'anchez and Szegedy \cite[Theorem~1.9]{CGS} already suffice for
qualitative decay. We give polynomial dependence using bounded-torsion
additive combinatorics. In particular we need no inverse theorem of order
higher than three.

Tang, Zhu, Bai, Wang and Chen \cite[Theorem~1.1]{Tang} determine the smallest
number of active questions per player at which four-player commuting
perfection can escape GHZ-equatorial strategies. The distinction between
escaping that class and obtaining~\eqref{eq:bias} is quantitative. A single
failure of phase factorization gives no decay rate as the number of questions
grows. We discuss the Klein example in Section~\ref{sec:scope}. Our joint law
is supported on just $|A|^2$ of the $|A|^4$ possible tuples. Thus the
independence requirement of the free-game bound in \cite[Theorem~1.4]{BB}
fails. The finite-field line games of \cite[Theorem~1.5]{BB} have a predicate
on a further scalar linear form and hypotheses on the characteristic which
are also absent here.

\paragraph{Conventions.}
Write $\T=\R/\Z$, $e(t)=\exp(2\pi\mathrm i t)$, and use uniform probability
for all finite averages unless weights are specified. For a biadditive form
$B:G^2\to\T$ write $B\tr(x,y)=B(y,x)$ and
$\im B=\{B(x,\cdot):x\in G\}$, the image of its row homomorphism.
Set $\ell(B)=\log_2|\im B|$. Use $\ell$ also for the logarithm
of the image size of any homomorphism. It is subadditive under addition
and cannot increase under precomposition or postcomposition. Alternating
means $B(x,x)=0$ for every $x$. This implies $B\tr=-B$ even at the prime
two, where the converse can fail. A function $Q:G\to\T$ is quadratic if
\[
  \partial^2 Q(x,y)=Q(x+y)-Q(x)-Q(y)+Q(0)
\]
is biadditive. Equivalently all third additive differences vanish. Indeed
the vanishing makes second differences independent of their base point,
and $\partial_{u+v}=\partial_u+\partial_v+\partial_u\partial_v$ gives additivity.
We allow linear and constant terms.

\input{obstruction}
\input{strategy}
\input{inverse}
\input{bounds}
\input{minimum}
\input{binary}
\input{scope}

\input{references}
\end{document}

%% file: obstruction.tex
\section{A mixed-order obstruction}\label{sec:ob}
We will use the following form of approximate noncommutation. It concerns
all homomorphisms of the underlying additive groups.

\begin{prop}\label{prop:ob}
For every positive even $d$ there are $A,T$ as in
Theorem~\ref{thm:main} and a perfect alternating form
$\omega:A^2\to\T$ such that $T$ and $T-I$ are invertible,
$\omega(x,Ty)=\omega(Tx,y)$ and $\omega(x,Tx)=0$. Whenever $B$ is
biadditive and $B-B\tr=\omega$, the form
\begin{equation}\label{eq:defect}
 \mathcal D_B(x,y)=B(x,Ty)-B(Tx,y)
 \quad\text{satisfies}\quad \ell(\mathcal D_B)>d/96 .
\end{equation}
Equivalently, if $D+D^*=I$ for the adjoint with respect to $\omega$,
then $\ell(TD-DT)>d/96$.
\end{prop}

\subsection{Three simultaneous rank tests}
\begin{lem}\label{lem:count}
Let $k$ be a finite field and $d>0$. There are three $d\times d$ matrices
over $k$ such that for every $Y$ satisfying
$\rk(Y-aI)\ge d/2$ for all $a\in k$, at least one of the three matrices
$X$ satisfies $\rk(YX-XY)>d/16$.
\end{lem}
\begin{proof}
Put $V=k^d$. We first bound the dimension of the centralizer of $Y$ by
$d^2/2$. Here is a proof over the ground field. If a subspace of
intertwiners $F\le\{f\in\End(V):fY=Yf\}$ vanishes on a subspace $W$, then
\[
  2\dim F\le d\cdot\dim(V/W).
\]
Induct on the codimension of $W$. If $v,Yv$ are independent modulo $W$,
the kernel of evaluation at $v$ also vanishes on $Yv$. The kernel thus
gains two dimensions of vanishing, and the evaluation costs at most $d$
dimensions. This gives the induction step. Otherwise take $W$ to be the
common kernel of $F$, enlarging it if necessary. This enlargement preserves
the absence of an independent pair. It is $Y$-invariant. The induced map
on $V/W$ preserves every line and hence is scalar, say $aI$ (the zero
quotient is immediate). Indeed comparison on a pair of independent vectors
and their sum equates their scalars. Each $f$ factors through $V/W$ into
$\ker(Y-aI)$, proving the bound. Taking $W=0$ gives the claim.

Set $r=\lfloor d/16\rfloor$ and $q=|k|$. At most $q^{2dr}$ matrices have
rank at most $r$, by factoring them through $k^r$. Every nonempty fiber of
$X\mapsto YX-XY$ has at most $q^{d^2/2}$ elements. For a fixed admissible
$Y$ the probability of failure with three independent uniform matrices
is at most $q^{3(2dr-d^2/2)}$. Even after summing over at most $q^{d^2}$
choices of $Y$, this is at most $q^{-d^2/8}<1$.
\end{proof}

Use the integral matrix
$J=\left(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\right)$
with blocks of size $d/2$. Write $\bar X$ for reduction modulo two and
$S=\bar J$. Label four layers by $0,1,2,3$, separately from the four
players. Use $M_{ii}=0$ and $M_{0j}=I$ for $j>0$. Put the three matrices
from Lemma~\ref{lem:count} over $\F_2$, lifted entrywise to $0,1$, on
edges $12,13,23$. On reverse edges take
\[
 M_{ji}=-J M_{ij}\tr J,\qquad M_{ji}\tr J=J M_{ij}.
\]
The following consequence will be useful. If $C_i\in\F_2^{d\times d}$
satisfy $C_i-C_i\tr=S$ and
\begin{equation}\label{eq:edges}
 \rk(C_i\bar M_{ij}-\bar M_{ji}\tr C_j)\le r'\qquad(i\ne j),
\end{equation}
then $d<48r'$. Indeed the identity edges give $\rk(C_i-C_0)\le r'$.
Put $Y=SC_0$. For $H=Y-aI$ the identity
$SH-(SH)\tr=S$ gives $2\rk H\ge d$. On every remaining edge the rank of
$[Y,\bar M_{ij}]$ is at most $3r'$, by multiplying~\eqref{eq:edges} by
$S$, using $S^2=I$, and replacing both end coefficients by $C_0$.
Lemma~\ref{lem:count} proves the assertion.

\subsection{Unequal cyclic orders and the rotation}
Set $e_i=4+2i$, $s_{ij}=3+i-j$ and
\[
 R=\bigoplus_{i=0}^3(\Z/2^{e_i}\Z)^d,\qquad A=R\oplus R,\qquad
 (Ux)_i=\sum_j 2^{s_{ij}} M_{ij}x_j .
\]
Thus $|A|=2^{2d(4+6+8+10)}$ and a generator in the last layer has
order $1024$. All $s_{ij}\ge0$. Since $s_{ij}+e_j-e_i=3-i+j\ge0$,
the formula for $U$ is well defined. A length-four path from $j$ to
$i$ has a factor $2^{12+i-j}$, and $12+i-j\ge e_i$. Hence $U^4=0$.
Define
\begin{align*}
 Z(x,x')&=(-x',x-x'), & V(x,x')&=(Ux,Ux'), & T&=Z+V,\\
 w(x,y)&=\sum_i 2^{-e_i} x_i\tr J y_i \pmod1, &
 \omega((x,x'),(y,y'))&=w(x,y)-w(x',y').
\end{align*}
The form $w$ is perfect since $J$ is unimodular, as is $\omega$.
The coefficient $2^{s_{ij}-e_i}=2^{-1-i-j}$ is symmetric in $i,j$.
The adjoint relation for the matrices shows that $U$ is self-adjoint for
$w$. The diagonal blocks vanish, so the off-diagonal terms cancel in
pairs in $w(x,Ux)$. Direct substitution gives the analogous two assertions
for $Z$ and $\omega$, and therefore for $T$. Checking the diagonal
separately avoids division by two.

We have $Z^2+Z+I=0$, so $Z^3=I$. Also $(Z-I)(Z+2I)=-3I$,
and multiplication by three is invertible on $A$. Since $V$ commutes
with $Z$ and is nilpotent, both $T$ and $T-I$ are invertible by a finite
geometric series. This proves pair bijectivity in~\eqref{eq:questions}.
An additional exact check is
\begin{equation}\label{eq:4096}
 T^{4096}=Z .
\end{equation}
Indeed only powers $V^k$ for $0\le k\le3$ can survive. For $k=1,2,3$
the binomial coefficients have $2$-adic valuations $12,11,12$,
respectively, so they annihilate $A$. Finally $4096\equiv1\bmod 3$.

\subsection{A contraction which removes the rotation}
For a generator $r_{ia}$ of the $a$th cyclic coordinate in layer $i$
write $g_{ia}=(r_{ia},0)$ and $h_{ia}=(0,r_{ia})$. For pairs of elements of
$A$ define
\[
 B^\natural((u,v),(x,y))=B(u,y)+B(v,x)+B(v,y),\qquad
 p_{ia}=(g_{ia},h_{ia}).
\]
This construction commutes with transposition. Its row at $(u,v)$ is
determined by the two rows $B(u,\cdot),B(v,\cdot)$, so
$\ell(B^\natural)\le2\ell(B)$. For $\sigma(u,v)=(v,-u-v)$ we have
\[
 B^\natural(p,\sigma q)=B^\natural(\sigma p,q).
\]
Both sides on $p=(u,v),q=(x,y)$ equal $-B(u,x)-B(u,y)-B(v,x)$.
On the generator pair $p_{ia}$, applying $Z$ to both entries acts by
$\sigma$. This is an identity of biadditive forms and uses no extra
linearity of $B$.

Identify $\F_2$ with $\T[2]$ by $\iota(1)=1/2$. Define binary matrices
$C_i$ by
\[
 \iota((C_i)_{ab})=2^{e_i-1} B^\natural(p_{ia},p_{ib}).
\]
The right hand side is killed by two. With $B-B\tr=\omega$, the skew
part is determined by $2^{e_i-1}(-J_{ab}/2^{e_i})$, giving
$C_i-C_i\tr=S$. Write $D_0=\mathcal D_B$. The crucial identity is
\begin{equation}\label{eq:isolate}
 2^{i+j}D_0^\natural(p_{ia},p_{jb})
  =\iota\big((C_i\bar M_{ij}-\bar M_{ji}\tr C_j)_{ab}\big).
\end{equation}
To see this, expand $T$ in both slots. The terms from $Z$ cancel as
just shown. In the first sum, for an intermediate layer $k$, the coefficient
has power $i+j+s_{kj}=3+i+k$ of two. The form value is killed by
$2^{\min(e_i,e_k)}$. The difference of exponents is $|i-k|-1$,
so only $k=i$ contributes, with exponent $e_i-1$. The second sum works
with $j$ in place of $i$, and gives the transposed block with the minus sign.

For fixed $i,j$, each binary sum of rows of the right side is obtained by
evaluating the left side with the corresponding sum of first arguments.
The map $\iota$ is injective. The number of distinct rows in the binary
row span is therefore at most $|\im D_0|^2$. Apply~\eqref{eq:edges}
with $r'=2\ell(D_0)$ to get $d<96\ell(D_0)$.
Finally perfection identifies every $B$ uniquely with $B(x,y)=\omega(Dx,y)$.
Its skew part is $\omega$ precisely for $D+D^*=I$, and the defect becomes
$\omega((TD-DT)x,y)$. This proves Proposition~\ref{prop:ob}.
\hfill$\square$

%% file: strategy.tex
\section{From asymmetric local forms to binary answers}\label{sec:strategy}
For an endomorphism $U$ write $\omega_U(a,b)=\omega(a,Ub)$. Set
\[
 \omega_1=\omega_T-\omega,\qquad
 \omega_2=\omega_T-\omega_{T^2},\qquad
 \omega_3=-\omega_T,\qquad \omega_4=\omega.
\]
All four forms are alternating. In particular
$\omega(x,T^2x)=\omega(Tx,Tx)=0$. Expansion using self-adjointness gives
\begin{equation}\label{eq:isotropic}
 \sum_i\omega_i(P_iv,P_iw)=0 \qquad(v,w\in A^2).
\end{equation}
The pure blocks have operators $(T-I)-T+I$ and $(T-T^2)-T+T^2$.
The two cross blocks cancel between positions three and four.

\begin{lem}\label{lem:primitive}
On a finite abelian group, each alternating form $C$ equals $b-b\tr$ for
some biadditive $b$. Each symmetric form $C$ equals $\partial^2 Q$ with
$Q(0)=0$.
\end{lem}
\begin{proof}
Use a decomposition into cyclic groups with generators $a_j$ of orders
$m_j$. For an alternating form take the strictly upper triangular part
of its matrix. Each entry is killed by the two relevant orders, so this
defines a form. For a symmetric form, choose $\lambda_j\in\T$ with
$m_j\lambda_j=-\binom{m_j}{2}C(a_j,a_j)$ and put
\[
 Q\Big(\sum_j n_j a_j\Big)=
 \sum_j\Big(n_j\lambda_j+\binom{n_j}{2}C(a_j,a_j)\Big)
 +\sum_{j<k}n_jn_k C(a_j,a_k).
\]
Replacing $n_j$ by $n_j+m_j$ changes the value by zero in $\T$.
Polarization gives $C$.
\end{proof}

Choose local forms $b_i-b_i\tr=\omega_i$ and put
$b(v,w)=\sum_i b_i(P_i v,P_i w)$. By~\eqref{eq:isotropic}, $b$ is
symmetric. Choose $Q(0)=0$, $\partial^2 Q=-b$, and put $\rho=e(Q)$.
The sign in this choice gives
\begin{equation}\label{eq:cocycle}
 \rho(v)\rho(w)= e(b(v,w))\rho(v+w).
\end{equation}
Since $2Q(v)+b(v,v)$ is additive, it is
$\lambda_1(x)+\lambda_2(y)$ for additive $\lambda_i:A\to\T$.
Set $\lambda_3=\lambda_4=0$. Fix any local choices
\[
 \alpha_i(u)^2=e\big(b_i(u,u)-\lambda_i(u)\big),\qquad
 s(v)=\rho(v)\prod_i\alpha_i(P_i v).
\]
Each $\alpha_i$ is unimodular and $s(v)^2=1$ pointwise. Products of
arbitrary local contractions absorb these four factors without changing
their allowed norms. In this construction the phases can all be chosen
with a bounded common denominator, using the bounded orders in $A^2$.
The matrices and the coefficients of the polynomial and bilinear forms
require $O(d^2)$ bits. A fixed rule for taking square roots suffices.

\subsection{A perfect strategy with zero correlation away from the support}
On $\C[A]$ define $R_i(u)\ket a=e(b_i(u,a))\ket{a+u}$.
These are unitaries satisfying
$R_i(u)R_i(t)=e(b_i(u,t))R_i(u+t)$. Write $Pv=(P_i v)_{i=1}^4$ and
$H=P(A^2)$. The vector
\[
 \psi=|A|^{-1}\sum_{v\in A^2}\overline{\rho(v)}\,\ket{Pv}
\]
has norm one, since $P$ is injective. For a promised tuple $Pw$, the
tensor product of the $R_i(P_iw)$ sends $\psi$ to $\rho(w)\psi$.
Indeed the coefficient at $P(w+v)$, prior to normalization, is
$\overline{\rho(v)}e(b(w,v))=\rho(w)\overline{\rho(w+v)}$
by~\eqref{eq:cocycle}. With $V_i(u)=\alpha_i(u)R_i(u)$ the eigenvalue
is $s(w)$.

Give each player one further qubit and share
$(\ket{0000}+\ket{1111})\otimes\psi/\sqrt2$. Player $i$ measures
\[
  M_i(u)=\begin{pmatrix}0&V_i(u)\\V_i(u)^*&0\end{pmatrix}.
\]
It is Hermitian and squares to the identity. The two branches are exchanged
with eigenvalues $s(w)$ and $\overline{s(w)}=s(w)$. For any $z\notin H$
the shifted supports $H+z$ and $H-z$ are both disjoint from $H$.
Consequently the expectation of the product is zero. In detail the
projectors for reply $a_i$ are $(I+a_iM_i)/2$. Summing their tensor
products over all replies gives the identity, and weighting by the product
of the replies gives $\bigotimes_i M_i$. Thus on the promise the product
is correct with certainty, and off the promise it is a fair sign.

\subsection{The quadratic obstruction}
\begin{lem}\label{lem:quadratic}
For all quadratic $Q_i:A\to\T$,
\begin{equation}\label{eq:quad}
 \abs{\E_v e\Big(Q(v)+\sum_i Q_i(P_i v)\Big)}<2^{-d/384}.
\end{equation}
\end{lem}
\begin{proof}
Put $B_i=\partial^2 Q_i$ and $c_i=b_i-B_i$.
The polar form of the phase in~\eqref{eq:quad} is $-C$, where
$C(v,w)=\sum_i c_i(P_iv,P_iw)$. The two cross restrictions are
\begin{align*}
 C((x,0),(0,y))&=c_3(x,y)+c_4(x,Ty),\\
 C((0,x),(y,0))&=c_3(x,y)+c_4(Tx,y).
\end{align*}
Their difference is $\mathcal D_{c_4}(x,y)$. Even though $C$ is symmetric,
the two displayed blocks are transposes, and their values at the same
ordered arguments can differ. The image of the difference has size at
most $|\im C|^2$. Since $c_4-c_4\tr=\omega$, Proposition~\ref{prop:ob}
implies $\ell(C)>d/192$.

If $F$ has polar form $C'$, then
\[
 \abs{\E_x e(F(x))}^2
  =\E_h e(F(h)-F(0))\E_x e(C'(h,x))
  \ \le\ \Pr_h[C'(h,\cdot)=0]=2^{-\ell(C')}.
\]
The inner mean vanishes for nontrivial characters. Taking the square
root with $C'=-C$ gives~\eqref{eq:quad}.
\end{proof}

%% file: inverse.tex
\section{Quantitative quadratic inversion in the required groups}\label{sec:inverse}
For a complex function on a finite abelian group $G$ put
$\Delta_h f(x)=f(x+h)\overline{f(x)}$ and
\[
  \|f\|_{U^3}^8=\E_{h,k,l,x}\Delta_l\Delta_k\Delta_h f(x).
\]
We use multiplicative notation for character values, additive notation
for the dual group and $\widehat f(\xi)=\E_x f(x)\overline{\xi(x)}$.
The eighth moment is real and nonnegative by averaging the last difference.

\begin{thm}\label{thm:inverse}
Suppose $2^m G=0$, $m\ge1$, and $|f|\le1$. If $0<\delta\le\|f\|_{U^3}^8$,
some quadratic $Q:G\to\T$ satisfies
\[
 \abs{\E_x f(x)e(-Q(x))}
   \ge (\theta\rho)^{2m+1}\rho^m,\qquad
 \theta=\delta/2,\quad \rho=\theta(\theta^4/2)^{b_m},
\]
where $b_m=4+m+28(256\cdot 2^{3m}+1)$.
In particular the bound is polynomial in the threshold for each fixed $m$.
\end{thm}
The use of the eighth moment as input matters for the exponents below.
The trivial group causes no exception. The proof follows the frequency
graph method of Green and Tao \cite[Proposition~5.4]{GT}, with an explicit
energy estimate. It uses the bounded-torsion covering theorem of Gowers,
Green, Manners and Tao \cite[Theorem~1.1]{GGMT} and a complemented subgroup
as in \cite[Proposition~4.4 and Remark~4.9]{CGS}. We spell out the passage
from a frequency coset to a global scalar phase, including the treatment
of vertical characters.

\subsection{A graph with many parallelograms}
Let $N=|G|$. By Parseval,
\begin{equation}\label{eq:parseval}
 \E_h\abs{\E_x F(x+h)\overline{L(x)}}^2
  =\sum_\xi |\widehat F(\xi)|^2|\widehat L(\xi)|^2
  \le \max_\xi|\widehat F(\xi)|^2
\end{equation}
if $\E |L|^2\le1$. Apply this with $F=L=\Delta_h f$ for each fixed $h$
and average over $h$. For a maximizing frequency $\xi_h$,
$c_h=|\widehat{\Delta_h f}(\xi_h)|^2$ satisfies $\E_h c_h\ge\delta$.
Let $J_0=\{h:c_h\ge\theta\}$ and
$\Gamma=\{(h,\xi_h):h\in J_0\}$. Then
$M=\E_h\1_{J_0}(h)c_h\ge\theta$ and
$\theta N\le|\Gamma|\le N$.

Denote by $E(\Gamma)$ the number of ordered additive quadruples with
equal pair sums. We claim $E(\Gamma)\ge M^4N^3$.
For $a_k(h)=\1_{J_0}(h)\overline{\xi_h(k)}$ and $b_k=\Delta_k f$,
expanding the square in $c_h$ gives
\[
 M=\E_k\E_h a_k(h)\E_x b_k(x+h)\overline{b_k(x)}.
\]
At fixed $k$ the last two averages are a weighted sum of
$\widehat a_k(-\xi)$ with weights $|\widehat b_k(\xi)|^2$ of total at
most one. Their modulus to the fourth power is at most
$\sum_\xi|\widehat a_k(\xi)|^4=\|a_k\|_{U^2}^4$.
By convexity $M^4\le\E_k\|a_k\|_{U^2}^4$. On expanding the parallelogram
average, orthogonality in $k$ keeps exactly those four vertices in $J_0$
whose frequencies obey the same additive relation. Every ordered additive
quadruple of the graph arises once, proving the claim.

Set $K=\theta^{-4}$. We have $|\Gamma|^3\le K E(\Gamma)$. The
Balog--Szemer\'edi--Gowers lemma in the form \cite[\texttt{BSG\_self'}]{AC}
yields a nonempty $B\subseteq\Gamma$ with
$|\Gamma|\le16K|B|$ and $|B-B|\le 2^{14}K^6|B|$.
For the sumset, the Pl\"unnecke--Ruzsa inequality gives
$|B+B|\le |B-B|^2/|B|\le(2K)^{28}|B|$.
More explicitly, a nonempty $X\subseteq B$ minimizing
$|X-B|/|X|$ has $|X-B-B|\le (|B-B|/|B|)^2|X|$
by the minimal-growth form of the inequality.
This bounds $|B+B|$ by translating $-B-B$ into $X-B-B$.
The bounds $|\Gamma|\le(2K)^4|B|$ and $|B+B|\le(2K)^{28}|B|$
also follow from \cite[Theorem~5.2]{GT}, which gives $64K$ and
$2^{42}K^6$ for the size and difference ratios, since $K\ge16$.
Both $G$ and $\widehat G$ are killed by $2^m$. In this case the explicit
covering bound in \cite[\texttt{torsion\_PFR}]{PFR} gives a subgroup
$H\le G\times\widehat G$, $|H|\le |B|$, and at most
$2^m((2K)^{28})^{256\cdot 2^{3m}+1}$ translates covering $B$.
Here the published covering theorem has an implicit exponent constant.
We use its explicit formal version, with $2^m\le(2K)^m$.
One translate $z_0+H$ thus contains at least $\rho N$ points of $\Gamma$,
since $|\Gamma|\ge\theta N$ and $|\Gamma|/|B|\le(2K)^4$. Write $\pi(h,\xi)=h$. The first coordinates
of those points are distinct, so
\begin{equation}\label{eq:popular}
 [G:\pi H]\le \rho^{-1},\qquad |H|\le N.
\end{equation}

\subsection{Modulated translations and the radical}\label{sec:rad}
For $z=(h,\xi)$ define $V_z f(x)=\overline{\xi(x)}f(x+h)$.
These unitaries satisfy
$V_zV_w=\overline{\eta(h)}V_{z+w}$ for $w=(k,\eta)$.
Our inner product $\langle u,v\rangle=\E_x u(x)\overline{v(x)}$
is linear in the first variable. With $g=V_{z_0}^* f$,
\begin{equation}\label{eq:theta}
 \Theta=\E_{z\in H}|\langle V_z f,g\rangle|^2\ge\theta\rho.
\end{equation}
Indeed the absolute inner products correspond to the coefficients of
$\Delta_{h+h_0} f$ at $\xi+\xi_0$, and $|g|\le1$.

Write $z=(h_z,\xi_z)$ and $\chi_z(r)=\xi_z(h_r)\overline{\xi_r(h_z)}$.
The radical $R_0$ consists of the $z\in H$ for which this character of
$H$ is trivial. We prove
\begin{equation}\label{eq:rad}
 [H:R_0]\le\Theta^{-2}.
\end{equation}
For $c:H\to\C$ set $\mathcal T c(r)=\E_z c(z)\chi_z(r)$. Expanding
the square, writing $z=t+v$ and averaging $\chi_v$ over $r$ gives
\[
 \E_r|\mathcal T c(r)|^2
 =\E_v\1_{R_0}(v)\operatorname{Re}\E_t c(t+v)\overline{c(t)}
 \le \frac{|R_0|}{|H|}\E_t |c(t)|^2
\]
by Cauchy--Schwarz and translation invariance. To retain this second
moment, let $u_z=V_z f$, $a_z=\langle u_z,g\rangle$,
$B_0=\E_z\overline{a_z}u_z$ and $b_r=\langle B_0,u_r\rangle$.
Since $\langle B_0,g\rangle=\Theta$ and
$\|B_0\|_2^2=\E_r a_r b_r$, two applications of Cauchy--Schwarz give
\[
 \Theta^4\le\|B_0\|_2^4\le\Theta\,\E_r|b_r|^2 .
\]
In $b_r=\E_{x,z}\overline{a_z}u_z(x)\overline{u_r(x)}$ put
$y=x+h_r+h_z$ for each fixed $r,z$. Then
\begin{align*}
 b_r&=\E_y f(y-h_r)\xi_r(y-h_r)\,\mathcal T c_y(r),\\
 c_y(z)&=\overline{a_z f(y-h_z)\xi_z(y-h_z)} .
\end{align*}
Indeed the remaining phase is
$\xi_z(h_r)\overline{\xi_r(h_z)}$, which is precisely $\chi_z(r)$.
The outside factor has modulus at most one, and $|c_y(z)|\le|a_z|$.
Consequently
\[
 \E_r|b_r|^2\le\E_{y,r}|\mathcal T c_y(r)|^2
       \le \frac{|R_0|}{|H|}\Theta .
\]
Cancelling $\Theta^2>0$ proves~\eqref{eq:rad}.
Combining with~\eqref{eq:popular} gives
$[G:\pi R_0]\le\rho^{-1}(\theta\rho)^{-2}$, since
$[\pi H:\pi R_0]\le[H:R_0]$.
\subsection{Finding a direct factor and integrating the phase}
We need the following elementary version of the complement step.

\begin{lem}\label{lem:factor}
Whenever $2^m G=0$ and $U\le G$, there is a direct summand $K_0$ of $G$
contained in $U$ with $[G:K_0]\le [G:U]^m$.
\end{lem}
\begin{proof}
Induct on $[G:U]$. For $U=G$ take $K_0=G$. Otherwise there is a
nonzero homomorphism $\lambda:G\to\Z/2\Z$ vanishing on $U$, by the
cyclic decomposition of $G/U$. Among the generators of a cyclic decomposition
of $G$ detected by $\lambda$, choose one of smallest order $2^j$. Define a
map to $\Z/2^j\Z$ sending every detected generator to $1$ and the others
to zero. This is well defined by minimality, is split by the chosen generator,
and reduces to $\lambda$ modulo two. Its kernel $L$ is a direct summand
of index $2^j\le2^m$. As $L+U\subseteq\ker\lambda$,
$[L:L\cap U]=[G:U]/[G:L+U]\le[G:U]/2$.
Apply induction in $L$ and multiply indices. A direct summand of $L$
is a direct summand of $G$.
\end{proof}

Apply the lemma to $U=\pi R_0$ and put $K_0=K'$.
For each $h\in K'$ choose \emph{any} lift $\sigma(h)=(h,\xi_h')\in R_0$.
For $h,t\in K'$, set $e(C(h,t))=\xi_h'(t)$. A vertical element of $R_0$
is trivial on $K'$ by pairing with a lift of each $t$. This proves
independence from the lift and additivity in $h$. Symmetry follows from
the definition of the radical. No homomorphic section is required.

For fixed $h$, $a+\sigma(h)$ is uniform on $H$ if $a$ is. Averaging over
$h$ and choosing $a$ with at least the mean, then replacing $g$ by
$g'=V_a^*g$, gives
\[
  \E_{h\in K'}\abs{\langle V_{\sigma(h)}f,g'\rangle}^2\ge\Theta .
\]
Write $x=u+t$ with $u$ uniform on $G$ and $t$ uniform on $K'$ independent.
Apply convexity of the squared modulus to the average in $u$.
The factor $\overline{\xi_h'(u)}$ is constant in $t$ and disappears.
For some single $u$ we have
\begin{equation}\label{eq:coset}
 \E_{h\in K'}\abs{\E_{t\in K'} f(u+t+h)\overline{g'(u+t)}
                          e(-C(h,t))}^2\ge\Theta .
\end{equation}
By Lemma~\ref{lem:primitive} choose $Q_0(0)=0$ on $K'$ with polar form
$C$. Put $F(t)=f(u+t)e(-Q_0(t))$ and $L(t)=g'(u+t)e(-Q_0(t))$.
The inner expression in~\eqref{eq:coset} equals
$\E_t F(t+h)\overline{L(t)}$ up to a phase depending only on $h$.
Equation~\eqref{eq:parseval} provides a Fourier coefficient of $F$ of
modulus at least $\sqrt\Theta$.

Absorb this character into $Q_0$ and extend the resulting phase by
composing with $x\mapsto p(x-u)$, where $p:G\to K'$ is the retraction.
This is a global quadratic. To restrict to $u+K'$, multiply it by the
indicator of the coset, the average of all quotient characters at $x-u$.
The resulting correlation on $G$ has modulus at least
$\sqrt\Theta/[G:K']$. One character in the average attains at least this
modulus, and only adds an affine term. Since $\sqrt\Theta\ge\theta\rho$
and $[G:K']\le(\rho^{-1}(\theta\rho)^{-2})^m$, this finishes the proof of
Theorem~\ref{thm:inverse}. \hfill$\square$

%% file: bounds.tex
\section{Eliminating arbitrary local functions}\label{sec:upper}
We complete the proof of Theorem~\ref{thm:main}. Write
$\mathcal L(f_1,\dots,f_4)=\E_v\rho(v)\prod_i f_i(P_i v)$.
All four inputs are complex contractions. The next step is the four-player
version of the argument in \cite[\S\S6--7]{Bare}.

\begin{lem}\label{lem:cs}
For every $i$, $|\mathcal L|\le\|f_i\|_{U^3(A)}$.
\end{lem}
\begin{proof}
If $u$ is bounded by one and constant on cosets of $K$, Cauchy--Schwarz
on the quotient gives
\[
  |\E_v u(v)F(v)|^2\le\E_v\E_{h\in K}\Delta_hF(v),
\]
where $v$ is uniform on the whole group and only $h$ is restricted to $K$. This is the mean squared modulus of the coset
averages. Use $K=\ker P_j$ for the three $j\ne i$ successively.
At each step average over directions already chosen using Jensen, then
apply this inequality for each fixed choice. Differencing preserves the
invariances of the remaining factors. After three steps only the third
multiplicative difference of $\rho(f_i\circ P_i)$ remains. The factor
from $\rho$ is one. Each $P_i$ maps $\ker P_j$ onto $A$ by pair
bijectivity. The base point and the three projected directions are thus
independent uniform elements of $A$, which gives the eighth moment.
\end{proof}

\subsection{Replacement and exponents}
Suppose $a=|\mathcal L|>0$. To replace slot $i$ define
\[
 h_i(u)=\E\Big[\rho(v)\prod_{j\ne i}f_j(P_jv)\ \Big|\ P_i v=u\Big].
\]
The contraction bound and Cauchy--Schwarz give
$a^2\le\E |h_i|^2$. Substituting $\overline{h_i}$ in the same slot and
applying Lemma~\ref{lem:cs} gives
$\E |h_i|^2\le\|h_i\|_{U^3}$. Thus its eighth moment is at least $a^{16}$.
We may apply Theorem~\ref{thm:inverse} with $\delta=a^{16}/2$.
For $m=10$ write
\[
 b_*=b_{10},\qquad p=52+124b_*,\qquad u=52+155b_* .
\]
The inverse theorem gives correlation at least $2^{-u}\delta^p$.
Replace $f_i$ by the returned quadratic phase, absorbing the minus sign
into its exponent. The new modulus is at least $2^{-(u+p)}a^{16p}$.
Recompute the conditional function after every replacement. The other
three inputs at each step are still contractions. After all four steps,
with $q=16p$ and $L=(u+p)(1+q+q^2+q^3)$, we obtain
\begin{equation}\label{eq:replace}
  2^{-L}|\mathcal L|^{q^4}
  \le \abs{\E_v e\Big(Q(v)+\sum_i Q_i(P_i v)\Big)}
  < 2^{-d/384}.
\end{equation}
The strict inequality is Lemma~\ref{lem:quadratic}. Hence for $d\ge768L$
we can take $c_\infty=1/(768q^4)$. These constants serve to establish
asymptotic decay. For instance $b_*=7\,696\,581\,394\,474$ and
$p=954\,376\,092\,914\,828$. The explicit onset is much too large
to predict the bias in small examples.

For each remaining $d$ the maximum modulus exists by compactness of the
finite product of closed disks. If it were one, every local value would
have modulus one by surjectivity. Each local function would have $U^3$
norm one by Lemma~\ref{lem:cs}. The average of its third differences would
be one with every summand of modulus one, so each third difference would
be identically one. Taking arguments in $\T$, each function would be a
quadratic phase. This contradicts Lemma~\ref{lem:quadratic}. A positive
rate for the finitely many remaining chosen games now exists by taking
a minimum, using any positive rate for an identically zero bound. Local
absorption of $\alpha_i$ proves~\eqref{eq:bias}. \hfill$\square$

\paragraph{Qualitative dependence.}
For a fixed lower bound $a\ge\eps>0$, one may instead apply
\cite[Theorem~1.9]{CGS} with $U^3$ threshold $\eps^2/2$. This gives a
strictly positive replacement threshold uniform in the group. Repeating
four times gives a positive final threshold depending only on $\eps$,
which contradicts~\eqref{eq:quad} for large $d$. This argument uses no
polynomial dependence. The more general qualitative inverse theorem
\cite[Theorem~1.11]{JST} also suffices at $k=2$. In the formal development the same implication is
proved separately, and the threshold is supplied by the proved inverse theorem.

\subsection{Communication and local dimension}\label{sec:comm}
On the promise, three players send one measured sign each to the fourth.
For the total function the fourth player can use the same three bits.
With probability $1/3$ output $+1$ unconditionally. Otherwise output
the product. The error on a positive promised tuple is zero, on a negative
one it is $1/3$, and elsewhere it is $(2/3)(1/2)=1/3$.
The random choice is a private uniform trit, independent of the measurement.

For the six-bit protocol use two independent copies and output $-1$ only
if both products are negative. On the promise they are equal to the target.
Off the promise they are independent fair signs, so the error is $1/4$.
There are six transmitted bits and local dimension $(2|A|)^2$ across the
two copies. This protocol uses no public randomness.

In the classical binary blackboard model, the public randomness and the
transcript determine termination and the next speaker. Each edge sends
one bit. At termination the fourth player outputs a sign privately.
Fix all public and private random choices, independently of the inputs.
A transcript describes an intersection of local constraints. At its leaf,
multiply the designated player's local indicator by its local answer.
The signed contribution from that leaf is then bounded by~\eqref{eq:bias}.
There are at most $2^k$ leaves at cost $k$, including when the cost bound
is guaranteed only on the promise, by truncating elsewhere. Averaging over
fixed coins preserves the bound. There are finitely many deterministic
trees of bounded depth over finite alphabets, so grouping the random
tapes into these trees suffices. Mean error at most $1/3$ under the
uniform promise gives
\[
  1/3\le 2^{k-cd},\qquad k\ge cd-\log_2 3 .
\]
The total function inherits this lower bound. One other question suffices
for the output player to reconstruct $v$ on the promise. On arbitrary
inputs the other three players can send their full questions. These
protocols cost $56d$ and $168d$ bits. This proves Corollary~\ref{cor:comm}.
Publishing the decision costs at most one more bit. If the expected cost
is $C$ over both the coins and the uniform \emph{promised} inputs, truncate
after $\lfloor12C\rfloor$ bits. The probability of truncation is at most
$1/12$ by Markov's inequality (zero for $C=0$). This leaves bias at least
$1/6$, giving $12C\ge cd-\log_2 6$. This argument also applies to a
worst-input expected budget. It does not imply a lower bound for expected
cost under the uniform distribution on the entire ambient product.

\paragraph{A one-copy alternative.}
The original construction also admits a $27$-bit protocol with public
coins. Choose a uniform character of $A^4/H$. Pull its argument back to
$A^4$ and write it as the sum of four local arguments. Each of the first
three players sends the nearest multiple of $1/16$ to its argument,
using four bits and breaking ties consistently. The fourth adds its exact
argument and accepts if the distance in $\T$ to zero is at most $3/32$.
Members of $H$ always pass. Off $H$, acceptance implies that the exact
sum lies within $3/16$ of zero. Evaluation on a fixed nonzero class maps
the uniform character to the uniform law on a nontrivial cyclic group of
order a power of two. This follows by extending characters of the cyclic
subgroup generated by the class. Translation by a character evaluating
to a half-turn makes the two acceptance events disjoint. The chance of a
false positive is at most $1/2$. Equivalently for order $r$ the bound is
$(1+2\lfloor3r/16\rfloor)/r\le1/2$. Use two independent tests. Output
$+1$ on any failure, otherwise use the product from one copy of the game.
The cost is $2\cdot12+3$ and the error is at most $1/4$.

\paragraph{Dimension.}
For any pure state with coefficients $\lambda_a$ in a product basis and
local dimensions $D_i$, expand the signed correlation in its two basis
indices. Each matrix entry of a contraction is bounded by one, so
\eqref{eq:bias} bounds the modulus by
$2^{-cd}(\sum_a|\lambda_a|)^2\le 2^{-cd}\prod_iD_i$.
Mixtures obey the same bound. Thus bias at least $\eta>0$ requires
$\sum_i\log_2 D_i\ge cd+\log_2\eta$. The bound concerns the sum, with no
individual lower bound asserted. This argument follows \cite[\S8]{Bare}.

%% file: minimum.tex
\section{Why three players cannot suffice}\label{sec:minimum}
The three-player bound follows from two earlier results. On the finite
support, Bene Watts and Helton \cite[Definition~2.4 and Theorem~2.7]{WH}
give a perfect MERP strategy on a GHZ state when the commuting value is
one. Such a strategy is a Schmidt strategy. Bannink et al.\
\cite[Theorem~1.2 and the paragraph following it]{BB} therefore give
classical winning probability at least $\omega(\mathrm{UAG}_{3,2})=3/4$,
hence bias at least $2(3/4)-1=1/2$. The separate estimate in
\cite[Theorem~2.8]{WH} is weaker. We give a direct argument here to
make the steps used in the formalization explicit.

\begin{thm}\label{thm:min}
Every finite three-player XOR game of commuting-operator value one has
a factorization of its target into three local phases and has classical
bias at least $1/2$. Under the same hypothesis the classical bias is one for one or two players.
\end{thm}

Write $E$ for the finite set of positive-mass clauses, $a_i:E\to X_i$
for the questions, and $s_e$ for the target. For a finite set $Y$, denote
by $\mathcal F(Y)$ its free group with letters $[y]$. Choose $e_0\in E$
and let $F=\mathcal F(E)$. Use the maps
\[
 p_i:F\longrightarrow\mathcal F(X_i),\qquad
 p_i([e])=[a_i(e)][a_i(e_0)]^{-1},\qquad K_i=\ker p_i.
\]
Let $\chi:F\to\{\pm1\}$ send $[e]$ to $s_e/s_{e_0}$.

\paragraph{The operator implication.}
For a commuting strategy write $U_e$ for the product of the three local
Hermitian involutions. On a unit vector $\psi$ the squared residual
$\|U_e\psi-s_e\psi\|^2$ is four times the conditional loss. For supremal
value one a sequence of strategies therefore has all residuals tending
to zero, since there are finitely many clauses of positive mass. With
$[e]$ represented by $U_e U_{e_0}^{-1}$, every fixed word acts on $\psi$
within $o(1)$ of its scalar $\chi$ by telescoping the errors, including
inverse letters. Cross-player commutation makes the product the identity
on $\cap_i K_i$. Hence $\chi$ kills this intersection. This reasoning
also applies with four players.

The projective convention entails no loss for binary measurements. A
Hermitian contraction $A$ can be dilated on a private two-dimensional
ancilla to the involution with diagonal blocks $A,-A$ and both off-diagonal
blocks $(I-A^2)^{1/2}$. Functions of commuting self-adjoint operators
commute across parties. With all ancillas initially in their first basis
state, compression of a product with one operator per player preserves
its expectation. A mixed state may be purified.

\paragraph{The group calculation.}
Join two clauses $e,f$ when $a_i(e)=a_i(f)$ for some common player $i$.
Each question, tagged by its player, belongs to just one connected component.
Restrict $E$ and $F$ to a component and choose its own base clause.
Then $K_1K_2K_3=F$, since the base letter is trivial in the quotient and
adjacent letters become equal there. We prove
\begin{equation}\label{eq:kernels}
  \bigcap_{i=1}^3(K_i F')=(K_1\cap K_2\cap K_3)F',\qquad F'=[F,F].
\end{equation}

For any two of the kernels let $J=K_i K_j$. If $N\lhd F$ and $JN=F$,
choose a representative in $N$ of each element of $F/J$, choosing one
for the identity. Mapping each free letter to the chosen representative
of its coset defines an endomorphism $u$ with image in $N$ and
$x u(x)^{-1}\in J$. It kills $J$ because the assignment is constant on
each $a_i$-fiber and each $a_j$-fiber, with the base letter sent to one.
Indeed either constancy condition gives a factorization through the
corresponding $p_i$ or $p_j$. This splitting property holds also for
$J=F$.

To see the consequence, use normal subgroups $K,L,M$ with $KLM=F$,
assuming the splitting property for $KM$ and $KL$. Let $u$ kill $KM$
and take values in $L$, and let $v$ kill $KL$ and take values in $M$,
as just constructed. Then
\begin{equation}\label{eq:keygroup}
 F'\cap KL\cap KM\ \subseteq\ K[L,M].
\end{equation}
In $F/(K[L,M])$ the images of $L,M$ commute and generate the quotient.
The image of $xv(x)^{-1}u(x)^{-1}$ lies in both images, hence is central.
It defines a homomorphism of $x$ because the images of $u$ and $v$
commute elementwise and the error is central. This homomorphism kills
$F'$. On $KL\cap KM$, both $u$ and $v$ are trivial. This proves
\eqref{eq:keygroup}.

If $y\in L\cap M$ also lies in $KF'$, write $y=kw$ with $k\in K$
and $w\in F'$. Now $w\in KL\cap KM$. By~\eqref{eq:keygroup},
$y=k'c$ with $c\in[L,M]\subseteq L\cap M$. Thus $k'\in K\cap L\cap M$.
Starting with a word on the left of~\eqref{eq:kernels}, first adjust it
modulo $F'$ into $K_1$. Apply this argument with
$(K,L,M)=(K_2,K_1,F)$ and then with $(K_3,K_1,K_2)$.
This establishes the forward inclusion. The reverse one is immediate.

\paragraph{Phases and rounding.}
The sign character kills $F'$ as well as $\cap_i K_i$, so by
\eqref{eq:kernels} it factors through the image of $F$ in
$\prod_i (F/K_i)_{\rm ab}$. Identify the signs with $\{0,1/2\}$ in $\T$.
Extend the resulting character to the ambient abelian group by divisibility
of $\T$. For finitely generated groups, one may adjoin generators one at a
time and take a root at the first positive multiple already specified.
The extension is a sum of three local characters. The image of each
clause letter in each factor depends only on the corresponding question.
Absorb $s_{e_0}$ into one factor and glue the components to obtain
$s_e=e(\sum_i u_i(a_i(e)))$.

Scale arbitrary real lifts of the three arguments by four. Round the
first two down to integers and the third to the greatest integer strictly
below it. Their fractional remainders sum to one or two, since the total
is integral. Reduce the rounded integers modulo four and add a uniform
triple of shifts with sum zero. Use the sign function
$r(0)=r(3)=1$, $r(1)=r(2)=-1$. The four entries
$\sum_{x,y}r(x)r(y)r(t-x-y)$ for $t=0,1,2,3$ are $-8,-8,8,8$.
Thus for a positive target the product has mean $1/2$, and for a negative
one mean $-1/2$. Some deterministic shifts give bias at least $1/2$.
For fewer players pad with identity observables and absorb the dummy
players' constant phases into the first factor. In two factors with
product a sign, the two phase arguments are opposites modulo $1/2$.
Choosing representatives in $[0,1/2)$ for the first and $(-1/2,0]$
for the second makes their representative sum zero. The remaining
half-turns give exact local signs, also covering the one-player case.
This proves Theorem~\ref{thm:min}. \hfill$\square$

%% file: binary.tex
\section{A limitation for complete binary linear supports}\label{sec:binary}
An integer relation on a finite support $E$ is a vector $n\in\Z^E$.
Let $K$ be the lattice of relations with zero sum on each fiber of
each question map. A relation is \emph{ordered} if it is the signed
multiplicity vector of an alternating word $v_1w_1^{-1}\cdots v_rw_r^{-1}$
of support points whose image in every question alphabet freely reduces
to the empty word. Write $\mathcal O$ for these relations.
Concatenation and inversion give a subgroup and $\mathcal O\subseteq K$.
These are the integer and word obstructions related to the methods of
\cite{WHKN,WH,Tang,BM}.

\begin{prop}\label{prop:binary}
Let $W_i$ be finite vector spaces over $\F_2$, and let the support be
\emph{all} of a subspace $E\le\bigoplus_{i=1}^4 W_i$ projecting onto
every pair of summands. Then $\mathcal O=K$. Every XOR target of
commuting-operator value one on this support is a product of local
phases. Its classical bias is at least $1/4$ under every law with
this support.
\end{prop}

We first prove the algebraic fact at which exponent two enters.

\begin{lem}\label{lem:split}
Let alternating biadditive forms $c_i:W_i^2\to\T$ satisfy
$\sum_i c_i(P_i v,P_i w)=0$ on $E^2$. There are biadditive $b_i$ with
$b_i-b_i\tr=c_i$ and $\sum_i b_i(P_i v,P_i w)=0$ on $E^2$.
\end{lem}
\begin{proof}
Pass to the quotient of each $W_i$ by the radical of $c_i$, and take
the image of $E$. The forms are now nondegenerate. A point with two
zero coordinates has the other two zero as well, by pairing it with
an arbitrary pair in the complementary coordinates. Thus all pair
projections of the image are bijective. The four dimensions are equal.
Choose the first two coordinates as parameters. Each of the last two
is the sum of two invertible maps, by the other pair bijections.
By using the two summands in the third question as new coordinates
and normalizing the first coefficient of the fourth, we obtain
$(x,y,x+y,x+Ty)$ on a common space $W$.

Put $\omega=c_4$. Substitution of pure and mixed arguments gives
$c_3(x,y)=-\omega(x,Ty)=-\omega(Tx,y)$ and determines the other two
forms as in Section~\ref{sec:strategy}. In particular $\omega(x,Tx)=0$.
Identify $\T[2]$ with $\F_2$. We claim that $W$ splits into two
complementary $T$-invariant isotropic subspaces.
For each $u$ the cyclic subspace spanned by $u,Tu,\dots$ is isotropic
because moving powers across the pairing reduces each entry to
$\omega(z,z)$ or $\omega(z,Tz)$. In nonzero dimension take $u$ whose cyclic subspace has
largest dimension $r$. Its first $r$ iterates starting with $u$ are a basis.
By nondegeneracy choose $v$ pairing to one with $T^{r-1}u$ and to zero
with all preceding iterates. The matrix of
$\omega(T^i u,T^j v)$, $0\le i,j<r$, has zeros before the antidiagonal
and ones on it. Hence the cyclic subspace of $v$ also has dimension $r$
by maximality, and the two spaces pair perfectly. Their intersection is
zero by isotropy, their sum is nondegenerate, and the orthogonal complement
is $T$-invariant. Induction on this complement proves the claim, with the
zero-dimensional case automatic.

Project to the first isotropic subspace along the second. The projection
$D$ commutes with $T$ and satisfies
$\omega(Dx,y)+\omega(x,Dy)=\omega(x,y)$. This identity holds for
all $c_i$ because they use polynomials in $T$. Take
$b_i(x,y)=c_i(Dx,y)$. Applying $D$ in all four positions preserves the
normalized support, so the sum of the $b_i$ vanishes. Pull back through
the identifications and quotient maps.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:binary}]
Use free groups $F_i$ on the nonzero elements of $W_i$, with symbols
$x_{i,a}$ and convention $x_{i,0}=1$. Put $F=\prod_i F_i$ and let
$S\le F$ be generated by $g_v=(x_{i,P_i v})_i$, $v\in E$. We prove
\begin{equation}\label{eq:derived}
 S\cap F'=[S,S].
\end{equation}
The group $S$ surjects onto each pair of factors. Given three arbitrary
elements of $F_i$, lift them to $S$ with each lift trivial at a different
one of the three other positions. Their iterated commutator is supported
only at $i$. With $[a,b]=aba^{-1}b^{-1}$ this proves
$\prod_i [[F_i,F_i],F_i]\le [S,S]$. Denote this product by $N$.
Consequently $F'/N$ is central in $F/N$.

If~\eqref{eq:derived} fails, a character $\chi:S\to\T$ detects some
element of $S\cap F'$, since the characters of the abelianization
separate points. Its restriction there descends modulo $N$ and extends to
$F'/N$ by divisibility. On the local commutator $[x_{i,a},x_{i,b}]$
let the extension have value $c_i(a,b)$. These functions vanish on the
axes and on the diagonal. Applying the character to $[g_v,g_w]$ gives
\[
  \sum_i c_i(P_i v,P_i w)=0 .
\]
They are biadditive. Indeed take three differences of this last equation
on $E^2$ at zero. For any fixed $i$, project the three directions to
$(x,0),(y,0),(0,z)$ at $i$, making each direction zero on a different
one of the other three players. Pair surjectivity allows these choices.
The only surviving expression is
$c_i(x+y,z)-c_i(x,z)-c_i(y,z)$. Interchange the two variables for the
other additivity.

Choose the $b_i$ from Lemma~\ref{lem:split}. Map $F_i$ to the central
extension $W_i\times\T$ with multiplication
\[
 (a,t)(b,u)=(a+b,t+u+b_i(a,b))
\]
by $x_{i,a}\mapsto(a,0)$. Biadditivity gives associativity, and the
commutator has central coordinate $c_i(a,b)$. On $S$ the sum of the four
central coordinates is additive by the vanishing sum in the lemma. It
is zero on every $g_v$, hence identically zero. On $F'$ the same sum is
a character killing $N$. It agrees with the previous extension on every
generator commutator. These generate $F'/N$ since commutators are central
there. On $S\cap F'$ this contradicts the choice of $\chi$, proving
\eqref{eq:derived}.

For $n\in K$, take a word of those signed multiplicities. Its image in
$S$ is in $F'$, hence in $[S,S]$. Multiply by a product of lifted
commutators to kill its image without changing multiplicities. Substitute
$v\,0^{-1}$ for every positive point letter $v$, and $0\,v^{-1}$ for an
inverse. Total signed multiplicity is zero, so the count at $0$ is
unchanged. This word is alternating. Its local readings are images under
$x_{i,a}\mapsto[a][0]^{-1}$ of trivial words, proving $\mathcal O=K$.

By the operator implication in Section~\ref{sec:minimum} the target
character kills every ordered relation. It thus factors through the image
of the integer marginal map and extends to all question coordinates,
giving local phases. The real-part expansion alone gives bias at least
$1/8$ by optimizing one real local function at a time. For the stated
bound, scale the four lifts by eight, round the first three down and
the last strictly down, and add uniform shifts of total zero modulo
eight. The remainders sum to one, two or three. Take the output $+1$
at residues $0,1,6,7$ and $-1$ elsewhere. Summing the product over
the $8^3$ shifts gives $128,192,128$ at total residues $5,6,7$ and
their negatives at $1,2,3$, by circular convolution. The mean signed
score is at least $1/4$ at every clause. Fixing the shifts proves the claim.
\end{proof}

The supports of Theorem~\ref{thm:main} satisfy $\mathcal O\subsetneq K$,
since equality would factor the sign into local phases whose conjugates
contradict~\eqref{eq:bias}. Proposition~\ref{prop:binary} excludes
a precise class of supports. In particular it says nothing about an
arbitrary subset of a binary subspace, even a subset projecting onto
each single question alphabet. It does not imply that mixed torsion is
necessary in other constructions.

%% file: scope.tex
\section{Scope, attribution and checks}\label{sec:scope}

\paragraph{What the comparison with small games shows.}
The eight-clause Klein game in \cite[Table~1, Theorems~1.1 and 4.2]{Tang}
has four active questions per player. With the uniform weights, the
all-positive strategy already has bias $3/4$, since just one target is
negative. A manuscript of He \cite[Theorem~3]{He} gives a finite tensor
strategy for the same signed support. Failure of phase factorization
in a fixed game makes the maximum complex product correlation strictly
less than one by compactness. Freezing all but one coordinate gives the
same strict bound for every XOR power. This supplies no rate of decay.
In particular Braverman and Minzer's parallel repetition theorem
\cite[Theorem~1.3]{BM} concerns success in all coordinates.
An XOR of the targets defines a different event. Their ordered contradiction
criterion \cite[Lemmas~2.3 and 3.5]{BM} for exponential correlation decay
uses the absence of a commuting embedding, whereas our games have a perfect
tensor realization. The games constructed here use matrices selected jointly
in all $d$ coordinates. The Klein support also illustrates the role of
pair surjectivity in Proposition~\ref{prop:binary}. Its eight points
form a binary subspace, namely the constant tuples plus their translate
by $(0,a,b,a+b)$ in the notation of \cite{Tang}. They cannot cover any
product of two four-element question sets.

\paragraph{Which tools are being used.}
The conditional replacements, rectangle argument and dimension estimate
are indebted to Barez \cite{Bare}. The frequency graph and direct-factor
steps have the antecedents described in Section~\ref{sec:inverse}.
The use of commuting subgroups of modulated translations is related to
stabilizer testing, for example \cite[\S2.2.2]{BCDG}.
For Schmidt states and the fixed clique-wise resources of
\cite[Theorems~1--2]{BBLV}, the quantum bias is at most a constant
times the classical bias. Such a restriction on the shared state
would therefore preclude our conclusion.
Our construction uses the four-layer obstruction of
Proposition~\ref{prop:ob} and the separation between scalar phases and
projective translations. The proof does not require the shared state to
be a qubit stabilizer state or the local observables to be Pauli products.
We make no independent priority claim for the polynomial inverse theorem,
the binary splitting lemma or the rounding constants. In particular our elementary $1/4$ in
Proposition~\ref{prop:binary} suffices to exclude separation. Once the
local phases are known, equatorial measurements on the four-qubit GHZ
state realize their signed product, and the angle-game result
\cite[Theorem~1.2 and Table~1]{BB} gives the stronger bias bound $1/3$.

\paragraph{Why grouping the six players does not suffice.}
A result of Diao \cite[Theorem~1]{Diao} is particularly relevant to
this comparison. Every pure qubit stabilizer state on at most four
parties can be transformed by party-local Clifford unitaries into a
uniform superposition $\ket{\mathcal C}$ over a binary linear code
$\mathcal C$, with positive amplitudes. Group the six laboratories of
\cite{Bare} into four, allowing each group the entire list of its
questions and using the product of its answers. The joint state is still
a pure stabilizer state. Each group's product observable is a Pauli up
to phase, which remains true after the local Clifford transformation.
In the new coordinates it has the form $\alpha_i X(x_i)Z(z_i)$,
with all three data determined locally. For concatenated labels $x,z$,
\[
 \bra{\mathcal C}X(x)Z(z)\ket{\mathcal C}
 =\1_{x\in\mathcal C}\1_{z\in\mathcal C^\perp}.
\]
Indeed a shift either preserves the code or takes it to a disjoint
coset, and the modulation averages to zero unless trivial on the code.
Perfection now forces $s=\prod_i\alpha_i$ on every clause. This gives
a dimension-independent classical lower bound. Thus direct grouping
cannot yield the desired separation, even when the grouped support
fails pair surjectivity.

The same result already implies Lemma~\ref{lem:split}. Quotient by the
radicals and identify the remaining forms, in units of $1/2$, with local
binary symplectic forms. The image of $E$ is isotropic. Extend it to
a Lagrangian in their direct sum. This is the label space of a pure
stabilizer state, as is seen by lifting a basis to independent commuting
Hermitian Paulis and taking their common positive eigenspace. The product
of their positive projectors has trace one, since only its identity term
has nonzero trace. In Diao's local coordinates the Lagrangian becomes
$\mathcal C\oplus\mathcal C^\perp$. The forms
$b_i((x,z),(x',z'))=z\cdot x'/2$ have the desired skew parts and sum
to zero on this space. Pull them back. Compare also
\cite[Lemmas~4--5, equation~(9)]{Diao}. Section~\ref{sec:binary} gives
a direct proof under our pair hypothesis and separately establishes the
passage from arbitrary ordered relations to forms. Neither the construction
nor the formal proof uses the stabilizer classification.

\paragraph{A small exact certificate.}
For $d=2$, take $M_{12}=E_{11}$, $M_{13}=E_{12}$ and $M_{23}=E_{21}$
in one-based matrix-unit notation. Only scalar matrices commute with all
three, which suffices for Lemma~\ref{lem:count} at this size. Here is a
check independent of the counting argument. Order the sixteen coordinates
by $u=4i+2a+h$ with $a,h\in\{0,1\}$, where $h$ selects the copy of $R$.
Put $q_u=2^{10-e_i}$ and write the matrix of the form in units of $1/1024$
as $\Omega=\bigoplus_i q_{4i}(J\otimes\diag(1,-1))$. Take its strictly
upper triangular part $C_0$. Every candidate matrix for $B$ is
$C_0+\sum_{a\le b} x_{ab} S_{ab}$, where $S_{ab}$ has value
$\max(q_a,q_b)$ at $(a,b),(b,a)$ and zero elsewhere, with just one
entry on the diagonal. Set $F(C)=CT-T\tr C$ and form the system
$Ax=b$ with columns $F(S_{ab})$ and right side $-F(C_0)$,
flattening $(u,v)$ to $16u+v$ starting at zero. The following nine rows
suffice modulo $1024$.
\[
\begin{array}{c|ccc}
\text{row indices}&7,22,23&15,30,31&111,126,127\\ \hline
\text{weight per row}&2&8&16
\end{array}
\]
The indicated functional kills all $136$ columns and takes value $512$
on $b$. This is also obtained by adding the contractions for edges $01,03,13$
in~\eqref{eq:isolate}. Replacing the three special matrices by identities
gives the negative control $F(C_0)=0$. These checks test exact splitting
in a small instance. The uniform rank estimate comes from the proof.

\paragraph{Formal record and use of AI.}
The accompanying Lean~4 development uses Mathlib, the collaborative
\texttt{teorth/pfr} project \cite{PFR} and the \texttt{add-combi} library
\cite{AC}. The proofs instantiate the binary-matrix construction in this
article. The finite-sum proof of~\eqref{eq:rad} supplies the rate.
The external mathematical sources give context and earlier results.
The declaration \texttt{Four.XOR.threshold} gives the equivalence for
every positive $t$ in one model with a joint law on all question tuples.

The Lean sources and verification scripts are available at
\url{https://github.com/Foubel/four-player-xor-games/tree/v1.0.0}.

\paragraph{AI use and contributor roles.}
This work was produced primarily with OpenAI Codex (GPT-6.3 Astra). Codex found the mixed-torsion construction in this work, developed the mathematical arguments, searched for counterexamples, drafted and revised the manuscript, and wrote the Lean formalization and verification scripts using the libraries credited above. Codex also performed the computational checks and assisted with the literature review.

Fouad Belhia directed the investigation, selected the four-player problem for further study, requested adversarial checks and formal verification, and directed preparation for release. He relayed advice from Anthropic Claude on the Lake configuration for PFR and AddCombi. The contributor credit does not claim that he devised the construction or independently proved the results.

AI-assisted checks and formal verification do not constitute independent human peer review. Formal verification concerns the encoded statements and their proofs. Interpreting those statements and assessing priority require separate judgment.

\paragraph{License.}
This manuscript is offered under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
to the extent of the rights held by the contributor. Third-party
materials retain their own terms.

%% file: FourPlayers.bbl
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{BB}
T. Bannink, J. Bri\"et, H. Buhrman, F. Labib and T. Lee.
Bounding quantum-classical separations for classes of nonlocal games.
\emph{STACS 2019}, LIPIcs 126, article 12.
\href{https://doi.org/10.4230/LIPIcs.STACS.2019.12}{doi:10.4230/LIPIcs.STACS.2019.12}.
Numbering from \arx{1811.11068v1} (2018).

\bibitem{Bare}
S. Barez (liqsweep). Perfect quantum XOR games for six players with
exponentially small classical bias. \hex{2612.00042v1}, 1 December 2026.
The repository credits OpenAI Codex for the proofs.

\bibitem{WH}
A. Bene Watts and J. W. Helton.
3XOR games with perfect commuting operator strategies have perfect tensor
product strategies and are decidable in polynomial time.
\emph{Communications in Mathematical Physics}.
\href{https://doi.org/10.1007/s00220-022-04615-3}{doi:10.1007/s00220-022-04615-3}.
Numbering from \arx{2010.16290v2} (2023).

\bibitem{WHKN}
A. Bene Watts, A. W. Harrow, G. Kanwar and A. Natarajan.
Algorithms, bounds, and strategies for entangled XOR games.
\emph{ITCS 2019}, LIPIcs 124, article 10. \arx{1801.00821v1}.

\bibitem{BM}
M. Braverman and D. Minzer.
Parallel repetition for $k$-player XOR games. \arx{2610.30455v1} (2026).
\href{https://eccc.weizmann.ac.il/report/2026/285/}{ECCC TR26-285}.

\bibitem{BBT}
G. Brassard, A. Broadbent and A. Tapp.
Multi-party pseudo-telepathy. \arx{quant-ph/0306042v1} (2003).

\bibitem{BBLV}
J. Bri\"et, H. Buhrman, T. Lee and T. Vidick.
Multiplayer XOR games and quantum communication complexity with
clique-wise entanglement. \arx{0911.4007v1} (2009).

\bibitem{BCDG}
J. Bri\"et, D. Castro-Silva, A. Dutt and T. Gur.
Additive combinatorics and quantum information theory.
\arx{2612.18993v1} (2026).

\bibitem{BV}
J. Bri\"et and T. Vidick.
Explicit lower and upper bounds on the entangled value of multiplayer
XOR games. \emph{Communications in Mathematical Physics}.
\href{https://doi.org/10.1007/s00220-012-1642-5}{doi:10.1007/s00220-012-1642-5}.
\arx{1108.5647v2}.

\bibitem{CGS}
P. Candela, D. Gonz\'alez-S\'anchez and B. Szegedy.
On the inverse theorem for Gowers norms in abelian groups of bounded torsion.
\emph{Discrete Analysis} 2026:5.
\href{https://doi.org/10.19086/da.169646}{doi:10.19086/da.169646}.
\arx{2311.13899v3}.

\bibitem{Diao}
Z. Diao. Four-party stabilizer states: unique factorization and a filtering gap.
\hex{2612.03826v1}, 18 December 2026.

\bibitem{AC}
Y. Dillies, B. Mehta and the AddCombi contributors.
\emph{Additive combinatorics in Lean}.
\href{https://github.com/leanprover-community/add-combi/tree/e6fb8d30cd318865f82227d711885831c1f0f578}{\texttt{leanprover-community/add-combi}},
revision \texttt{e6fb8d30cd31}, \texttt{AddCombi/BSG.lean}.

\bibitem{PFR}
A. Anderson, M. Bak\v{s}ys, M. Bayer, M. Collares, R. Degenne, Y. Dillies,
B. Eltschig, S. Gou\"ezel, K. Kyt\"ol\"a, R. Lewis, P. Lezeau, et al.
\emph{Formalization of the Polynomial Freiman--Ruzsa Conjecture of Marton}.
\href{https://github.com/teorth/pfr/tree/ebe2d96230b1abb190f74592aace441a0f10fe09}{\texttt{teorth/pfr}},
revision \texttt{ebe2d96230b1}, \texttt{PFR/TorsionEndgame.lean}.

\bibitem{GGMT}
W. T. Gowers, B. Green, F. Manners and T. Tao.
Marton's conjecture in abelian groups with bounded torsion.
\arx{2404.02244v2} (2024).

\bibitem{GT}
B. Green and T. Tao. An inverse theorem for the Gowers $U^3(G)$ norm.
\emph{Proceedings of the Edinburgh Mathematical Society} 51 (2008), 73--153.
\arx{math/0503014v4}.

\bibitem{He}
Z. He. Three-question robustness and the minimum Klein obstruction in
four-player XOR games. Zenodo, version 1.0, 3 December 2026.
\href{https://doi.org/10.5281/zenodo.24799281}{doi:10.5281/zenodo.24799281},
\href{https://zenodo.org/records/24799282}{record 24799282}.

\bibitem{JST}
A. Jamneshan, O. Shalom and T. Tao.
Polynomial towers and inverse Gowers theory for bounded-exponent groups.
\arx{2601.00961v2} (2026).

\bibitem{Tang}
Z. Tang, C. Zhu, G. Bai, X. Wang and R. Chen.
A sharp local-question threshold for GHZ-equatorial completeness in
four-player XOR games. \arx{2608.11139v1} (2026).
\href{https://github.com/QuAIR/Four-Player-XOR-Games}{Companion Lean development}.
\end{thebibliography}
